\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{leftmargin=2.4em,topsep=3pt,itemsep=2pt}
\setlist[itemize]{leftmargin=2em,topsep=3pt,itemsep=2pt}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\st}[1]{{}^{*}\mkern-2mu #1}      
\newcommand{\Om}{\Omega}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\dom}{dom}
\newcommand{\abs}[1]{\lvert #1\rvert}

\title{Differentiating hyperreal numbers: three questions of Alexander and Dawson}
\author{Joshua Crisafi}
\thanks{\emph{Version of 30 December 2026.} The proofs in this paper were found by Claude, an AI
  system made by Anthropic, and Theorems A, B and C were checked with the proof assistant Lean. See
  the statement on the use of AI before the references.}
\date{December 2026}
\hypersetup{pdftitle={Differentiating hyperreal numbers: three questions of Alexander and Dawson},
  pdfauthor={Joshua Crisafi}}

\begin{document}

\begin{abstract}
Let $\Om$ be the hyperreal number represented by the identity function on $\R$. Every hyperreal
number has the form $\st f(\Om)$ for a function $f\colon\R\to\R$, and it is tempting to call
$\st f'(\Om)$ its derivative. Alexander and Dawson proved that this is well defined if the
ultrafilter behind the hyperreals is idempotent and contains all the intervals $(0,\eps)$. They asked
three questions, which we answer. For every ultrafilter $p$ on $\R$, the derivative is well defined if
and only if no member of $p$ is a discrete set, and every hyperreal number has a derivative if and only
if some member of $p$ is a discrete set. So for each $p$ exactly one of the two is true. In
particular, the ultrafilters of Alexander and Dawson always leave some hyperreal numbers without a
derivative, and there are many other ultrafilters for which the derivative is well defined. For the
finite difference $\st f(n+\Om)-f(n)$ the answer is different: it is well defined if and only if the
ultrafilter is idempotent. The proofs were found by an AI system, and the main theorems are verified in
Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The problem}
Let $\Om$ be a hyperreal number that is not real. A function $f\colon\R\to\R$ extends to a function
$\st f$ on the hyperreal numbers, so there is a number $\st f(\Om)$, and if $f$ is differentiable there
is also a number $\st f'(\Om)$. Can we call $\st f'(\Om)$ the derivative \emph{of the number}
$\st f(\Om)$? For example, is
\[
  (\Om^3+e^{\Om})'=3\Om^2+e^{\Om}
\]
a sensible definition?

It is sensible only if the value $\st f(\Om)$ determines the value $\st f'(\Om)$. At a real number $a$
this fails, because $f(a)$ says nothing about $f'(a)$. At $\Om$ there is hope, because $\st f(\Om)$ knows
much more about $f$. The hyperreal numbers are built from an ultrafilter $p$ on~$\R$, a family of
sets of real numbers that we think of as large. If $\Om$ is the number represented by the identity
function, then
\begin{equation}\label{eq:key}
  \st f(\Om)=\st g(\Om)
  \quad\Longleftrightarrow\quad
  \{x\in\R: f(x)=g(x)\}\in p .
\end{equation}
So any two functions with the same value at $\Om$ agree on a large set. The question is whether their
derivatives must then agree on a large set, too.

Sometimes it is not. Suppose that $\Z\in p$, and let $f(x)=\sin\pi x$ and $g(x)=0$. These functions agree
on $\Z$, so $\st f(\Om)=\st g(\Om)=0$. But $f'(n)=\pm\pi$ for every integer $n$, so
$\st f'(\Om)\neq 0=\st g'(\Om)$. (This is the example in \cite[Proposition~4]{AD}.)

Alexander and Dawson \cite{AD} found ultrafilters for which the definition works.

\begin{theorem}[{\cite[Theorem~9, Corollary~10]{AD}}]\label{thm:AD}
Let $p$ be an idempotent ultrafilter on $\R$ that contains $(0,\eps)$ for every $\eps>0$. If
$\st f(\Om)=\st g(\Om)$, and if $\st f'(\Om)$ and $\st g'(\Om)$ exist, then $\st f'(\Om)=\st g'(\Om)$.
\end{theorem}

Here ``$\st f'(\Om)$ exists'' means that $f$ is differentiable at every point of some set in $p$. The
word \emph{idempotent} is explained in Section~\ref{ss:idem}. Alexander and Dawson also study the finite
difference $\Delta f(x)=\st f(x+\Om)-f(x)$, where now $\Om$ comes from an ultrafilter $q$ on
$\N=\{1,2,3,\dots\}$, and show that it is well defined on hyperreal numbers if $q$ is idempotent
\cite[Theorem~29, Corollary~30]{AD}. They leave three questions open:

\begin{itemize}
\item[\textbf{Q1.}] In the situation of Theorem~\ref{thm:AD}, does every hyperreal number have a
  derivative? In other words, can every hyperreal number be written as $\st f(\Om)$ with a function $f$ for
  which $\st f'(\Om)$ exists? ``Does this depend on $p$?''
\item[\textbf{Q2.}] They note that Theorem~\ref{thm:AD} also holds with $(-\eps,0)$ in place of $(0,\eps)$.
  Is the derivative well defined ``for any other type of ultrafilter''?
\item[\textbf{Q3.}] Is there a non-idempotent ultrafilter on $\N$ for which the finite difference is well
  defined?
\end{itemize}

\subsection{The answers}
A set $D\subseteq\R$ is \emph{discrete} if every point of $D$ is isolated in $D$: for every $d\in D$
there is an $r>0$ such that $D\cap(d-r,d+r)=\{d\}$. A discrete set need not be closed. For example,
$\{1,\frac12,\frac13,\dots\}$ is discrete, although its points accumulate at~$0$.

\begin{mainthm}\label{thm:A}
Let $p$ be an ultrafilter on $\R$. The derivative of hyperreal numbers, $\st f(\Om)\mapsto\st f'(\Om)$, is
well defined if and only if no member of $p$ is discrete.
\end{mainthm}

\begin{mainthm}\label{thm:B}
Let $p$ be an ultrafilter on $\R$. Every hyperreal number has a derivative if and only if some member
of $p$ is discrete.
\end{mainthm}

So we can never have both properties, and we always have one of them:

\begin{center}\smallskip
\begin{tabular}{lcc}
\toprule
 & Is the derivative & Does every hyperreal \\
 & well defined? & number have one? \\
\midrule
Some member of $p$ is discrete & no & yes \\
No member of $p$ is discrete & yes & no \\
\bottomrule
\end{tabular}
\end{center}

\begin{mainthm}\label{thm:C}
Let $q$ be an ultrafilter on $\N$. The finite difference of hyperreal numbers is well defined if and
only if $q$ is idempotent.
\end{mainthm}

This answers the three questions.

\begin{itemize}
\item[\textbf{Q1.}] No, and this does not depend on $p$. If $p$ is as in Theorem~\ref{thm:AD}, then no
  member of $p$ is discrete (Corollary~\ref{cor:idem}), so some hyperreal number has no derivative.
\item[\textbf{Q2.}] Yes. For example, the derivative is well defined for every ultrafilter that has no
  countable member, and there is such an ultrafilter that is not idempotent and for which $\Om$ is larger than
  every real number (Corollary~\ref{cor:other}). Theorem~\ref{thm:A} is the exact condition.
\item[\textbf{Q3.}] No. Alexander and Dawson expected this, for a reason that they call heuristic: a
  non-idempotent example would give a proof of Hindman's theorem without idempotent ultrafilters, ``which
  seems like it would be surprising''.
\end{itemize}

\section{\texorpdfstring{The number $\Om$}{The number Omega}}\label{sec:omega}

\subsection{Ultrafilters}
An \emph{ultrafilter} on a set $X$ is a family $p$ of subsets of $X$ with these properties: $\emptyset$
is not in $p$; a set that contains a member of $p$ is in $p$; the intersection of two members of $p$
is in $p$; and for every $S\subseteq X$ either $S$ or $X\setminus S$ is in $p$. If the set of all $x$
with a certain property is in $p$, we say that \emph{$p$-most $x$} have the property. We often use that
members of $p$ are not empty, and that if $A\cup B\in p$, then $A\in p$ or $B\in p$.

\subsection{\texorpdfstring{Hyperreal numbers as values at $\Om$}{Hyperreal numbers as values at
Omega}}\label{ss:star}
Let $p$ be an ultrafilter on $\R$. Every function $u\colon\R\to\R$ represents a hyperreal number, and
two functions represent the same number if and only if they are equal at $p$-most $x$. We calculate with
representatives pointwise, and a real number $r$ is represented by the constant function~$r$. Let
\[
  \Om\ \text{ be the hyperreal number represented by the identity function } x\mapsto x .
\]
A function $f\colon\R\to\R$ is applied to hyperreal numbers through their representatives: if $\xi$ is
represented by $u$, then $\st f(\xi)$ is the number represented by $x\mapsto f(u(x))$. For $\xi=\Om$ we
have $u(x)=x$, so
\[
  \st f(\Om)\ \text{ is the hyperreal number represented by the function } f \text{ itself.}
\]
Therefore every hyperreal number is $\st f(\Om)$ for some $f\colon\R\to\R$, and \eqref{eq:key} holds. We
need no other facts about hyperreal numbers. Alexander and Dawson usually write $[f]$ for the
number that we write $\st f(\Om)$, and they point out in \cite[Section~2]{AD} that the two are equal, so
their definition $[f]'=[f']$ is our $(\st f(\Om))'=\st f'(\Om)$. They also state Theorem~\ref{thm:AD} in our
form: there is ``a well-defined map which sends every $\st f(\Om)$ to $\st f'(\Om)$''
\cite[Section~3]{AD}.

For a set $S\subseteq\R$ we write $\Om\in\st S$ if $S\in p$. Thus $p$ is the list of all sets of real
numbers to which $\Om$ belongs. If $y$ is a real number, then $y+\Om$ is represented by $x\mapsto y+x$,
and we write
\begin{equation}\label{eq:shift}
  y+\Om\in\st S
  \quad\text{if}\quad
  \{x\in\R: y+x\in S\}\in p .
\end{equation}
The set in \eqref{eq:shift} is $S-y=\{s-y: s\in S\}$.

\subsection{The derivative}
Let $\dom(f')$ be the set of all points at which $f$ is differentiable. If $\dom(f')\in p$, we say that
$\st f'(\Om)$ \emph{exists}. It is the hyperreal number represented by $f'$, where we put $f'(x)=0$ for
$x\notin\dom(f')$. If $\dom(f')\notin p$, then $\st f'(\Om)$ does not exist.

\begin{definition}\label{def:main}
Let $p$ be an ultrafilter on $\R$.
\begin{enumerate}[label=(\alph*)]
\item The derivative is \emph{well defined} for $p$ if for all $f,g\colon\R\to\R$ for which
  $\st f'(\Om)$ and $\st g'(\Om)$ exist, $\st f(\Om)=\st g(\Om)$ implies $\st f'(\Om)=\st g'(\Om)$.
\item A hyperreal number $\xi$ \emph{has a derivative} if $\xi=\st f(\Om)$ for some $f$ for which
  $\st f'(\Om)$ exists.
\end{enumerate}
\end{definition}

If the derivative is well defined, the derivative of $\xi$ in (b) is $\xi'=\st f'(\Om)$, and it obeys the
usual rules for sums and products. Note that (b) asks for one suitable function $f$. Other
functions $g$ with $\st g(\Om)=\xi$ may be differentiable nowhere.

\begin{remark}\label{rem:principal}
Alexander and Dawson assume that $p$ is \emph{free}, that is, no set with one element is in $p$. We do not
need this assumption. If $\{a\}\in p$ for some $a\in\R$, then $\Om=a$ and $\st f(\Om)=f(a)$. The set
$\{a\}$ is discrete, and Theorems \ref{thm:A} and \ref{thm:B} just say that $f(a)$ does not determine
$f'(a)$, and that every real number is the value at $a$ of a function that is differentiable at $a$.
\end{remark}

\subsection{Discrete sets}
For a set $S\subseteq\R$, a point $x\in S$ is \emph{isolated in $S$} if $S\cap(x-r,x+r)=\{x\}$ for some
$r>0$. If $x\in S$ is not isolated in $S$, then there are points $x_k\in S$ with $x_k\neq x$ and
$x_k\to x$.

\begin{lemma}\label{lem:discrete}
\begin{enumerate}[label=(\alph*)]
\item For every $S\subseteq\R$, the set of all isolated points of $S$ is discrete.
\item Let $D$ be discrete. For $d\in D$ choose $r_d>0$ with $D\cap(d-r_d,d+r_d)=\{d\}$, and put
  $I_d=(d-\frac12r_d,\,d+\frac12r_d)$. Then the intervals $I_d$ are pairwise disjoint.
\item Discrete sets are countable and nowhere dense.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $D$ be the set of isolated points of $S$, and let $d\in D$. If $S\cap(d-r,d+r)=\{d\}$, then also
$D\cap(d-r,d+r)=\{d\}$, since $D\subseteq S$.

(b) Let $d\neq e$ be points of $D$. Then $e\notin(d-r_d,d+r_d)$ and $d\notin(e-r_e,e+r_e)$, so
$\abs{d-e}\geq\max(r_d,r_e)\geq\frac12r_d+\frac12r_e$. Hence $I_d$ and $I_e$ are disjoint.

(c) Each $I_d$ contains a rational number, and by (b) these are different for different $d$. So $D$ is
countable. Now let $J$ be a nonempty open interval. If $J$ contains a point $d\in D$, then
$J\cap(d,d+r_d)$ is a nonempty open interval without points of $D$. So every nonempty open interval
contains a nonempty open interval that does not meet $D$.
\end{proof}

\section{When is the derivative well defined?}\label{sec:A}

\subsection{Proof of Theorem~\ref{thm:A}}
\emph{Suppose that no member of $p$ is discrete.} Let $\st f(\Om)=\st g(\Om)$, and let $\st f'(\Om)$ and
$\st g'(\Om)$ exist. Then the set
\[
  S=\{x: f(x)=g(x)\}\cap\dom(f')\cap\dom(g')
\]
is in $p$. The set of its isolated points is discrete by Lemma~\ref{lem:discrete}(a), so it is not in
$p$. Hence $p$-most $x$ are points of $S$ that are not isolated in $S$. Let $x$ be such a point, and
choose $x_k\in S$ with $x_k\neq x$ and $x_k\to x$. Since $f=g$ on $S$,
\[
  \frac{f(x_k)-f(x)}{x_k-x}=\frac{g(x_k)-g(x)}{x_k-x}\qquad\text{for all }k.
\]
The left side tends to $f'(x)$ and the right side to $g'(x)$. So $f'(x)=g'(x)$ for $p$-most $x$, and this
means $\st f'(\Om)=\st g'(\Om)$.

\emph{Suppose that some $D\in p$ is discrete.} Choose the intervals $I_d$ as in
Lemma~\ref{lem:discrete}(b). They are disjoint, so we can define a function $g\colon\R\to\R$ by
\[
  g(x)=x-d\ \text{ for } x\in I_d,\ d\in D,\qquad\text{and}\qquad g(x)=0\ \text{ for all other } x
\]
(Figure~\ref{fig:g}). Let $f=0$. For every $d\in D$ we have $g(d)=0$ and $g'(d)=1$. Since $D\in p$, this
gives $\st g(\Om)=0=\st f(\Om)$, but $\st g'(\Om)=1$ and $\st f'(\Om)=0$. So the derivative is not well
defined. \qed

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=10.6cm,y=10.6cm]
  \draw[gray!70] (-0.06,0) -- (1.24,0);
  \foreach \d/\h in {1/0.125, 0.5/0.0417, 0.3333/0.0208, 0.25/0.0125, 0.2/0.00833, 0.1667/0.00595,
                     0.1429/0.00446, 0.125/0.00347, 0.1111/0.0028}{
    \draw[very thick,blue!60!black] (\d-\h,-\h) -- (\d+\h,\h);
    \fill (\d,0) circle[radius=1.1pt];
  }
  \foreach \d in {0.1,0.0909,0.0833,0.0769,0.0714,0.0667,0.0625,0.0588,0.0556,0.05,0.045,0.04,0.035,
                  0.03,0.025,0.02,0.015,0.01}{ \fill (\d,0) circle[radius=0.7pt]; }
  \draw (0,0.018) -- (0,-0.018) node[below] {\small $0$};
  \node[below=9pt] at (1,-0.0) {\small $1$};
  \node[below=9pt] at (0.5,0) {\small $\frac12$};
  \node[below=9pt] at (0.3333,0) {\small $\frac13$};
  \node[below=9pt] at (0.25,0) {\small $\frac14$};
\end{tikzpicture}
\caption{The function $g$ for the discrete set $D=\{1,\frac12,\frac13,\dots\}$. It is $0$ at every point
of $D$, but it has slope $1$ there. (Here $r_d$ is half the distance from $d$ to the nearest other point
of $D$.)}\label{fig:g}
\end{figure}

The first half of this proof is the argument that Alexander and Dawson use for Theorem~\ref{thm:AD}. The
new point is that it needs nothing about $p$ except that the isolated points of a member of $p$ never
form a member of $p$.

\subsection{Idempotent ultrafilters}\label{ss:idem}
An ultrafilter $p$ on $\R$ is \emph{idempotent} if for all $S\subseteq\R$
\[
  S\in p\quad\Longleftrightarrow\quad\{y\in\R: S-y\in p\}\in p .
\]
By \eqref{eq:shift} this says: $\Om\in\st S$ if and only if $y+\Om\in\st S$ for $p$-most $y$. In other
words, for every single set $S$, a typical number $y+\Om$ is in $\st S$ exactly when $\Om$ is. Following \cite{AD} we write
$p\in0^+$ if $(0,\eps)\in p$ for every real $\eps>0$, that is, if $\Om$ is a positive infinitesimal.
There are idempotent ultrafilters in $0^+$; see \cite[Lemma~7]{AD}, where this is derived from
\cite[Lemma~13.29, Theorem~13.31]{HS}.

\begin{corollary}\label{cor:idem}
If $p\in0^+$ is idempotent, then no member of $p$ is discrete. So Theorem~\ref{thm:A} contains
Theorem~\ref{thm:AD}.
\end{corollary}

\begin{proof}
Let $S\in p$. As $p$ is idempotent, $y+\Om\in\st S$ for $p$-most $y$. Since $S\in p$, there is such a $y$
in $S$. Let $\eps>0$ be real. The sets $S-y$ and $(0,\eps)$ are both in $p$, so there is an
$h\in(S-y)\cap(0,\eps)$. Then $y+h\in S$ and $0<h<\eps$. As $\eps$ was arbitrary, $y$ is not isolated
in $S$. So $S$ is not discrete.
\end{proof}

It is not enough that $\Om$ is a positive infinitesimal. There are ultrafilters $p\in0^+$ that contain
$D=\{1,\frac12,\frac13,\dots\}$, because $D$ meets every interval $(0,\eps)$. This $D$ is discrete, so
the derivative is not well defined for such $p$.

\subsection{Other ultrafilters}

\begin{corollary}\label{cor:other}
The derivative is well defined for the following ultrafilters $p$.
\begin{enumerate}[label=(\alph*)]
\item All ultrafilters that have no countable member. Among them there is an ultrafilter $p$ that is not
  idempotent and that contains $(M,\infty)$ for every $M\in\R$, so that $\Om$ is larger than every real
  number. This $p$ is not a translate, as in (c), of an ultrafilter for which $\Om$ is infinitesimal.
\item All ultrafilters that have no nowhere dense member. Among them there are free ultrafilters with
  $\Q\in p$.
\item All translates $c+p=\{S: S-c\in p\}$ with $c\in\R$ of an ultrafilter $p$ for which the derivative
  is well defined.
\end{enumerate}
\end{corollary}

\begin{proof}
In (a) and (b), no member of $p$ is discrete by Lemma~\ref{lem:discrete}(c). In (c), $D-c$ is discrete if
and only if $D$ is. So Theorem~\ref{thm:A} applies in all three cases, and it remains to show the
statements about existence.

(a) Let $A$ be the union of the intervals $(3k+1,3k+2)$ with $k\in\Z$. If $y,z\in A$, then $y+z\notin A$,
because $y+z$ lies in an interval $(3k+2,3k+4)$ with $k\in\Z$. For $M\in\R$ and a countable set $C$, the set
$(A\cap(M,\infty))\setminus C$ is not empty, and the intersection of two sets of this form is again of
this form. By Zorn's lemma there is an ultrafilter $p$ that contains all of them. It contains all intervals
$(M,\infty)$, and it contains no countable set $C$, because $C$ is disjoint from
$(A\cap(M,\infty))\setminus C$. The set $A$ is only needed to see that $p$ is not idempotent: we have $A\in p$,
but if $y\in A$, then $A-y$ is disjoint from $A$, so $A-y\notin p$. Thus $\{y:A-y\in p\}$ is disjoint
from $A$ and therefore not in $p$. Finally, let $p'$ be an ultrafilter for which $\Om$ is infinitesimal, that
is, $(-\eps,\eps)\in p'$ for every real $\eps>0$. Then $(c-1,c+1)\in c+p'$. This interval is disjoint from
$(c+1,\infty)$, which is in $p$. So $p\neq c+p'$.

(b) Finite unions of nowhere dense sets are nowhere dense, and $\Q$ is not nowhere dense. So the sets
$\Q\setminus E$ with $E$ nowhere dense are not empty, and the intersection of two of them is again of this
form. An ultrafilter that contains all of them contains $\Q$ and no nowhere dense set, in particular no
set with one element.
\end{proof}

\subsection{Smooth functions}
The function $g$ in the proof of Theorem~\ref{thm:A} is not continuous. This is not the reason for the
failure.

\begin{proposition}\label{prop:smooth}
If some member of $p$ is discrete, then there is a $C^\infty$ function $g\colon\R\to\R$ with
$\st g(\Om)=0$ and $\st g'(\Om)\neq0$. So Theorem~\ref{thm:A} remains true if only $C^\infty$ functions $f$
and $g$ are allowed.
\end{proposition}

\begin{proof}
Let $D\in p$ be discrete, with $r_d$ and $I_d$ as in Lemma~\ref{lem:discrete}(b). By
Lemma~\ref{lem:discrete}(c) we can list the points of $D$ as $d_0,d_1,d_2,\dots$ (a finite or an infinite
list). Let $\chi$ be a $C^\infty$ function that is $1$ near $0$ and $0$ outside $(-1,1)$, and let
\[
  \psi_n(x)=(x-d_n)\,\chi\bigl(2(x-d_n)/r_{d_n}\bigr).
\]
Then $\psi_n$ is $0$ outside $I_{d_n}$, and $\psi_n(d_n)=0$, $\psi_n'(d_n)=1$. All derivatives of $\psi_n$
are bounded, so there is a constant $c_n>0$ with $c_n\abs{\psi_n^{(k)}(x)}\leq2^{-n}$ for all $x$ and all
$k\leq n$. Let $g=\sum_nc_n\psi_n$. For each $k$, the series of the $k$-th derivatives converges uniformly,
so $g$ is a $C^\infty$ function. On $I_{d_n}$ it is equal to $c_n\psi_n$. Hence $g(d_n)=0$ and
$g'(d_n)=c_n\neq0$ for all~$n$, and the first claim follows since $D\in p$. With $f=0$ this gives one
direction of the second claim, and the other direction is part of Theorem~\ref{thm:A}.
\end{proof}

\section{When does every hyperreal number have a derivative?}\label{sec:B}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:B}, ``if''}{Proof of Theorem B, if}}
Let $D\in p$ be discrete, and let $\st F(\Om)$ be any hyperreal number, where $F\colon\R\to\R$. Take the
disjoint intervals $I_d$ of Lemma~\ref{lem:discrete}(b) and let $g(x)=F(d)$ for $x\in I_d$, $d\in D$, and
$g(x)=0$ for all other $x$. Then $g=F$ on $D$, so $\st g(\Om)=\st F(\Om)$. Near each $d\in D$ the function
$g$ is constant, so $D\subseteq\dom(g')$ and $\st g'(\Om)$ exists. So $\st F(\Om)$ has a derivative.

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:B}, ``only if''}{Proof of Theorem B, only if}}
Suppose that no member of $p$ is discrete. We have to find a function $F$ such that the number
$\st F(\Om)$ has no derivative. If $\st F(\Om)$ has a derivative, then there is a function $g$ with
$\st g(\Om)=\st F(\Om)$ for which $\st g'(\Om)$ exists, and then the set
\begin{equation}\label{eq:S}
  S=\{x: g(x)=F(x)\}\cap\dom(g')
\end{equation}
is in $p$. So we want a function $F$ that does not agree with any differentiable function on a set in
$p$. We write $\abs E$ for the Lebesgue measure of $E$, and we distinguish two cases.

\medskip
\noindent\textbf{Case 1: some $N\in p$ has measure $0$.} We use a function $F$ with infinite slope at
every point of $N$. For $n\geq1$ choose an open set $U_n\supseteq N$ with $\abs{U_n}\leq2^{-n}$, and let
\[
  F(x)=\sum_{n=1}^\infty F_n(x),\qquad F_n(x)=\abs{U_n\cap(-\infty,x)} .
\]
Since $0\leq F_n\leq2^{-n}$, the sum converges. Each $F_n$ is nondecreasing. Let $x\in N$ and let $m\geq1$
be an integer. Some open interval around $x$ is contained in $U_1\cap\dots\cap U_m$. If $h\neq0$ is so
small that $x+h$ is in this interval, then the quotient $(F_n(x+h)-F_n(x))/h$ is equal to $1$ for
$n\leq m$, and it is $\geq0$ for $n>m$. So $(F(x+h)-F(x))/h\geq m$. As $m$ was arbitrary,
\begin{equation}\label{eq:slope}
  \frac{F(x+h)-F(x)}h\to+\infty\quad\text{as }h\to0,\qquad\text{for every }x\in N .
\end{equation}
(Such functions are classical. Jarn\'ik proved a sharper result in 1933 \cite{Jarnik}; see the introduction
of \cite{RZ}.)

Suppose that $\st F(\Om)$ has a derivative, with $g$ and $S$ as in \eqref{eq:S}. Then $S\cap N$ is in $p$, so
it is not discrete. Hence there are $x\in S\cap N$ and $x_k\in S\cap N$ with $x_k\neq x$ and $x_k\to x$.
Since $g=F$ on $S$,
\[
  \frac{g(x_k)-g(x)}{x_k-x}=\frac{F(x_k)-F(x)}{x_k-x}\to+\infty
\]
by \eqref{eq:slope}. But the left side tends to the real number $g'(x)$, a contradiction.

\medskip
\noindent\textbf{Case 2: no member of $p$ has measure $0$.} (A set that is not measurable does not have
measure $0$, so members of $p$ may be non-measurable.) We use a function $F$ that jumps too much at
every scale. For $n\geq1$ let $\eps_n(x)\in\{0,1\}$ be the $n$-th binary digit of $x$ after the point,
that is, $\eps_n(x)=0$ if $\lfloor2^nx\rfloor$ is even and $\eps_n(x)=1$ if it is odd. Let
\[
  F(x)=\sum_{n=1}^\infty\eps_n(x)\,2^{-n/2}.
\]
This is a bounded Borel function. Suppose that $\st F(\Om)$ has a derivative, with $g$ and $S$ as in
\eqref{eq:S}. We derive a contradiction in three steps.

\emph{Step 1: $F$ satisfies a Lipschitz condition on a set $T$ of positive outer measure.} For an integer
$m\geq1$ let $S_m$ be the set of all $x\in S$ such that
\[
  \abs{g(y)-g(x)}\leq m\abs{y-x}\quad\text{for all $y$ with }\abs{y-x}\leq\tfrac1m .
\]
If $g$ is differentiable at $x$, then its difference quotients at $x$ are bounded near $x$. So $S$ is the
union of the sets $S_m$. By the assumption of Case~2, $S$ does not have measure $0$. Divide $\R$ into
countably many intervals of length $\frac1m$, for each $m$. As a countable union of sets of measure $0$ has
measure $0$, there are $m$ and an interval $J$ of length $\frac1m$ such that $T=S_m\cap J$ does not have
measure~$0$. For $x,y\in T$ we have $\abs{y-x}\leq\frac1m$, and therefore
\[
  \abs{F(y)-F(x)}=\abs{g(y)-g(x)}\leq m\abs{y-x} .
\]

\emph{Step 2: $F$ is equal to a Lipschitz function on a Borel set $E$ of positive measure.} The set $T$
need not be measurable, so we enlarge it. Let
\[
  L(x)=\inf_{t\in T}\bigl(F(t)+m\abs{x-t}\bigr)\qquad(x\in\R).
\]
The infimum is finite because $F$ is bounded. As an infimum of functions with Lipschitz constant $m$, the
function $L$ satisfies $\abs{L(y)-L(x)}\leq m\abs{y-x}$ for all $x,y\in\R$. By Step~1, $L=F$ on $T$. The set
$E=\{x: F(x)=L(x)\}$ is a Borel set that contains $T$, so $\abs E>0$.

\emph{Step 3: changing one binary digit gives a contradiction.} By Lebesgue's density theorem there is a
point $z$ such that $\abs{E\cap I}/\abs I$ tends to $1$ if $I$ runs through the dyadic intervals that contain
$z$ and the length $\abs I$ tends to~$0$. So for every large $n$ there is an interval
\[
  I=\bigl[k\,2^{-(n-1)},(k+1)\,2^{-(n-1)}\bigr),\quad k\in\Z,\qquad\text{with}\quad
  \abs{E\cap I}>\tfrac12\abs I=2^{-n}.
\]
Let $A$ be the part of $E$ in the left half of $I$, and $B$ the part of $E$ in the right half. The sets
$A+2^{-n}$ and $B$ both lie in the right half, which has length $2^{-n}$, and their measures add up to more
than $2^{-n}$. So they have a common point. Hence there is an $x\in A$ with $x+2^{-n}\in B$, and both $x$
and $x+2^{-n}$ are in $E$. These two numbers have the same binary digits except for the $n$-th, which is $0$
for $x$ and $1$ for $x+2^{-n}$. Therefore
\[
  2^{-n/2}=F(x+2^{-n})-F(x)=L(x+2^{-n})-L(x)\leq m\,2^{-n},
\]
that is, $2^{n/2}\leq m$. This is false for large $n$. \qed

\begin{corollary}\label{cor:Q1}
Let $p\in0^+$ be idempotent. Then there is a hyperreal number that has no derivative.
\end{corollary}

\begin{proof}
This follows from Corollary~\ref{cor:idem} and Theorem~\ref{thm:B}.
\end{proof}

\begin{remark}
In Case~2 the function $F$ does not depend on $p$. So the number $\st F(\Om)$ with
$F(x)=\sum_n\eps_n(x)2^{-n/2}$ has no derivative for any ultrafilter without members of measure~$0$. In
Case~1 our function depends on the null set~$N$.
\end{remark}

\section{Finite differences}\label{sec:C}

Now let $q$ be an ultrafilter on $\N=\{1,2,3,\dots\}$. The hyperreal numbers built from $q$ are represented
by functions $u\colon\N\to\R$, and two functions represent the same number if and only if they are equal at
$q$-most $n$. As before, let $\Om$ be the number represented by $n\mapsto n$. For $f\colon\R\to\R$ the number
$\st f(\Om)$ is represented by $n\mapsto f(n)$. So every hyperreal number is $\st f(\Om)$ for some $f$, and
\[
  \st f(\Om)=\st g(\Om)\quad\Longleftrightarrow\quad\{n\in\N: f(n)=g(n)\}\in q .
\]
If $n\in\N$, then $n+\Om$ is represented by $m\mapsto n+m$, and $\st f(n+\Om)$ is represented by
$m\mapsto f(n+m)$. The \emph{finite difference} of $f$ at $n$, with step $\Om$, is the hyperreal number
\[
  \Delta f(n)=\st f(n+\Om)-f(n).
\]
So $\Delta f(n)=\Delta g(n)$ means that $f(n+m)-f(n)=g(n+m)-g(n)$ for $q$-most $m$. (In \cite{AD},
$\Delta f(x)$ is defined for all real $x$, but only $x\in\N$ matters for the question.)

\begin{definition}
The finite difference is \emph{well defined} for $q$ if for all $f,g\colon\R\to\R$, $\st f(\Om)=\st g(\Om)$
implies that $\Delta f(n)=\Delta g(n)$ for $q$-most $n$.
\end{definition}

This is what \cite[Corollary~30]{AD} says. There, the sequence $\Delta f(1),\Delta f(2),\dots$ of hyperreal
numbers is itself taken modulo $q$, as an element of an iterated ultrapower, and two sequences give the same
element if and only if they are equal at $q$-most $n$.

For $S\subseteq\N$ and $n\in\N$ we write $\Om\in\st S$ if $S\in q$, and $n+\Om\in\st S$ if
$\{m\in\N: n+m\in S\}\in q$. As in Section~\ref{ss:idem}, $q$ is \emph{idempotent} if for all $S\subseteq\N$
\[
  \Om\in\st S\quad\Longleftrightarrow\quad n+\Om\in\st S\ \text{ for $q$-most } n .
\]

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\emph{``If''} is \cite[Theorem~29]{AD}. Here is the proof. Let $\st f(\Om)=\st g(\Om)$. Then the set
$S=\{n: f(n)=g(n)\}$ is in $q$, and since $q$ is idempotent, $n+\Om\in\st S$ for $q$-most $n$. So $q$-most
$n$ satisfy both $n\in S$ and $n+\Om\in\st S$. For such an $n$ we have $f(n)=g(n)$, and $f(n+m)=g(n+m)$ for
$q$-most $m$. Therefore $\Delta f(n)=\Delta g(n)$.

\emph{``Only if.''} Suppose that the finite difference is well defined for $q$. We first show:
\begin{equation}\label{eq:half}
  \text{if } \Om\in\st S,\ \text{ then } n+\Om\in\st S\ \text{ for $q$-most } n .
\end{equation}
Let $\Om\in\st S$, that is, $S\in q$. Let $f(x)=0$ for $x\in S$ and $f(x)=1$ for all other $x$, and let
$g=0$. Then $\st f(\Om)=0=\st g(\Om)$, so $\Delta f(n)=\Delta g(n)=0$ for $q$-most $n$. Since $S\in q$,
$q$-most $n$ satisfy both $n\in S$ and $\Delta f(n)=0$. For such an $n$ we have
$\st f(n+\Om)=f(n)=0$. This means that $f(n+m)=0$ for $q$-most $m$, that is, $n+m\in S$ for $q$-most~$m$.
So $n+\Om\in\st S$, and \eqref{eq:half} is proved.

It remains to show the converse of \eqref{eq:half}. This last step is known: Di Nasso proved that an
ultrafilter that satisfies \eqref{eq:half} for every $S$ is idempotent
\cite[(5)$\Rightarrow$(1) in Theorem~8.2 of the arXiv version]{DN}. Here is the argument. Suppose that $\Om\notin\st S$. Then
$\N\setminus S\in q$, and \eqref{eq:half} for the set $\N\setminus S$ says that for $q$-most $n$ we have
$n+m\notin S$ for $q$-most $m$. For these $n$ we have $n+\Om\notin\st S$. So it is not true that
$n+\Om\in\st S$ for $q$-most $n$. Hence $q$ is idempotent.
\end{proof}

The two halves of this paper differ for a simple reason. The derivative of $f$ at $x$ only needs points of
the set $\{f=g\}$ near $x$, and many ultrafilters provide them. The finite difference compares the values
at $n$ and at $n+\Om$, so it needs that a typical number $n+\Om$ is in $\st S$ whenever $\Om$ is. That is
idempotence.

\section*{Statement on the use of AI}

Claude Opus~5.6, an AI system made by Anthropic, found the three questions in \cite{AD}, found the theorems
and the proofs, and wrote the text of this paper and the Lean files. I chose this problem, asked for this
paper and chose its notation. I have checked every statement and every proof in this
paper, and I take full responsibility for its contents. The numbers cited from \cite{HS} are taken from
\cite{AD}. No specialist has refereed the paper. In December 2026 Claude searched the literature and public
code repositories and found no earlier answer to the three questions, but the search may have missed something. I would be grateful for corrections and references.

All theorems, lemmas, propositions and corollaries of this paper, and the answers to the three
questions, are verified in Lean~4 with the library Mathlib \cite{mathlib}, with no gaps and with no axioms
except the three standard ones of Lean. The files are in the folder \texttt{anc/} of the source of this
paper; \texttt{HyperDeriv.lean} says where each statement is. Lean guarantees that the theorems follow from
the definitions in the files, but not that these definitions express what \cite{AD} means. Google
DeepMind has published another formalization of \cite{AD}, which is also AI-generated \cite{DM}. It is proved in
Lean that our definitions agree with theirs for the hyperreal numbers, idempotent ultrafilters, $0^+$, the
set of all hyperreal numbers that have a derivative, and the finite difference. The definitions of
discrete sets and of ``the derivative is well defined'' are not part of this comparison.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}